\documentclass[11pt]{article}
\usepackage[letterpaper,top=.96in,bottom=.93in,left=.97in,right=.97in,headheight=16pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,graphicx,tikz}
\definecolor{ink}{HTML}{142F45}
\definecolor{teal}{HTML}{006965}
\definecolor{slate}{HTML}{455E6D}
\definecolor{pale}{HTML}{E8F3F0}
\definecolor{warm}{HTML}{A74720}
\definecolor{mist}{HTML}{EEF2F5}
\definecolor{link}{HTML}{035987}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=teal,citecolor=link,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Biclique domination and random intersection graphs},pdfsubject={Proposed proofs for independent verification},pdfauthor={}}
\makeatletter
\def\ps@research{\def\@oddhead{\small\sffamily\color{slate}\textcolor{teal}{\bfseries P000085}\quad Biclique profiles\hfill 12 DECEMBER 2026}
\let\@evenhead\@oddhead
\def\@oddfoot{\small\sffamily\color{slate}Extremal combinatorics\enspace / \enspace Research draft\hfill\bfseries\textcolor{teal}{\thepage}}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.4ex plus -1ex minus -.2ex}{1.5ex plus .2ex}{\raggedright\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.8ex minus -.2ex}{1.0ex plus .2ex}{\raggedright\sffamily\large\bfseries\color{teal}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2.3ex}{.7ex}{\raggedright\sffamily\normalsize\bfseries\color{ink}}}
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\@makecaption}[2]{\vskip6pt\small\color{slate}\noindent\textsf{\color{teal}\bfseries #1}\hspace{.7em}#2\par}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\projectref}[3]{%
  \emph{#2}. Proofs and People, project~\href{https://proofsandpeople.org/project/#1}{\textsf{#1}} (2026). #3%
  Accessed 13 December 2026. \mbox{\href{https://proofsandpeople.org/project/#1}{\sffamily https://proofsandpeople.org/project/#1}}}

\newcommand{\why}[1]{\par\medskip\noindent\textsf{\bfseries\color{teal}#1}\enspace\ignorespaces}
\tikzset{every picture/.style={font=\small\sffamily,text=ink,line cap=round,line join=round},vtx/.style={circle,draw=ink,fill=white,minimum size=5.6pt,inner sep=0pt,line width=.8pt},pt/.style={circle,fill=ink,inner sep=2.15pt},main/.style={draw=teal,line width=1.45pt},thinmain/.style={draw=teal,line width=.9pt},under/.style={draw=slate!70,line width=.8pt},accent/.style={draw=warm,line width=1.45pt},box/.style={rounded corners=3pt,fill=pale,draw=teal!50,align=center,inner sep=5pt},tag/.style={font=\footnotesize\sffamily,align=center}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Overview}{front}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
{\sffamily\bfseries\color{teal} EXTREMAL COMBINATORICS\hfill \href{https://proofsandpeople.org/project/P000085}{Proofs and People\enspace / \enspace P000085}}\par
{\color{teal}\rule{\linewidth}{.7pt}}\par\vspace{5pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{ink}\raggedright Biclique domination and random intersection graphs\par}\vspace{4pt}
Two familiar obstructions to a density inequality come from a constant graphon and from a union of cliques. We exhibit a third obstruction to Stoner's biclique conjecture. In her order of arguments, the first counterexample in our family has
\[
 \rho(K_{3,3},K_{5,2})=50/41>6/5.
\]
We determine the exponent in the conjectured range when the smaller side of the second biclique has size two. We then characterize simultaneous inequalities involving stars, bicliques with a side of size two, the edge and one further biclique, and give extensions to larger sides.
\begin{center}
\begin{tikzpicture}

\foreach \i in {0,1,2}{
\node[pt] (a\i) at (0,\i*.79){};\node[pt] (b\i) at (2.9,\i*.79){};}
\foreach \i in {0,1,2}{\foreach \j in {0,1,2}{\draw[thinmain] (a\i)--(b\j);}}
\node[tag] at (1.45,-.54){nine witnesses};
\node[box] (L) at (7.1,.79){$\lambda$};
\foreach \i in {0,1,2}{\node[pt] (c\i) at (5.4,\i*.79){};\node[pt] (d\i) at (8.8,\i*.79){};\draw[accent] (c\i)--(L)--(d\i);}
\node[tag] at (7.1,-.54){one shared witness};

\end{tikzpicture}\par\vspace{3pt}
\begin{minipage}{.94\linewidth}\small\color{slate}Two ways to certify a copy of $K_{3,3}$ in an intersection graph. Distinct labels can certify its edges separately, or one label can occur at all six vertices.\end{minipage}
\end{center}
\vfill
\renewcommand{\contentsname}{Contents}
\begingroup\setlength{\parskip}{1pt}\small\tableofcontents\endgroup
\vfill
{\color{slate}\hrule height .4pt}\par
{\small\color{slate}AI-generated research draft \enspace / \enspace 12 December 2026. The arguments and priority claims are open to independent verification. Project references updated 13 December 2026.}\par
\endgroup
\clearpage

\section*{An edge can have more than one explanation}

Take a graphon $W$, a symmetric measurable function $[0,1]^2\to[0,1]$. The density $t(J,W)$ is the expected product of the edge weights of $J$ on independent uniform points indexed by its vertices. For a constant graphon of value $p$, the negative logarithm of this density is $e(J)\log(1/p)$. For the union of $q$ equal cliques, a connected $J$ pays $(v(J)-1)\log q$, since all its vertices have to land in the same clique. These two tests lead to Stoner's proposed formula for a large class of comparisons between complete bipartite graphs~\cite[Conjecture 5.4]{2211.09870}.

Consider instead a vertex carrying a random subset of a pool of labels. Declare two vertices adjacent if they have a label in common. Even if each particular label is rare, there may be many ways to witness an edge. For a whole biclique one must compare the cost of choosing witnesses separately with the cost of making several vertices share a witness. This is the clique-cover calculation familiar from random intersection graphs, for example in Rybarczyk and Stark~\cite{1609.01699}. Here the freedom to tune the pool size and the inclusion probability makes the two tests above compete \emph{within the same host}.

\why{The first strict comparison in the example.}
For $K_{3,3}$ versus $K_{5,2}$, the constant test gives $10/9$ and the union of cliques gives $6/5$. The intersection example gives $50/41$. The difference from the larger classical test is just $4/205$. Small errors in a bound on the probability of a partially shared witness could lose the entire gain. The first proof therefore accounts for arbitrary covers before optimizing either parameter.

A second step is needed to certify the example as extremal. It compares moments of common neighbourhoods and then interpolates with the edge density. Keeping the latter visible gives more than a pairwise inequality. It leads to the joint profile studied in the second half of the paper, in the spirit of~\cite{2108.06377,2308.06242,2506.12151}. For a related use of nested labels, see the proof of the forest domination formula in~\cite[Theorem~1.1]{pnp-P000079}, where shared binary prefixes realize prescribed mutual information.
\section{A counterexample to Stoner's biclique conjecture}
\label{sec:stoner}

\href{https://arxiv.org/pdf/2211.09870\#page=2}{Stoner, Definition~1.3}, uses the argument order
\[
 \rho(G,H)=\sup_W\frac{\log t(H,W)}{\log t(G,W)}=C(H,G).
\]
Here we use graphons with both logarithms finite and the denominator nonzero. The case of interest consists of complete bipartite graphs. For $a\ge c\ge d>1$, $b\ge a$ and $b+d\ge a+c$,
\href{https://arxiv.org/pdf/2211.09870\#page=14}{her Conjecture~5.4} predicts
\[
 \rho(K_{a,c},K_{b,d})=
 \max\left\{\frac{bd}{ac},\frac{b+d-1}{a+c-1}\right\}.
\]
A random intersection graphon gives a third obstruction. We first use it to disprove the conjecture and then prove a matching upper bound when $d=2$.

\begin{theorem}\label{thm:stoner-counterexample}
For every integer $b\ge5$,
\[
 \rho(K_{3,3},K_{b,2})\ge\frac{2b^2}{9b-4}>
 \max\left\{\frac{2b}{9},\frac{b+1}{5}\right\}.
\]
In particular $\rho(K_{3,3},K_{5,2})\ge50/41>6/5$.
\end{theorem}

We give a general form of the construction. Write $v_J=|V(J)|$ and $e_J=|E(J)|$. For $v_F\ge3$, $e_F\ge2$, call $F$ \emph{2-balanced} if
\[
 m_2(F):=\max_{J\subseteq F,\ v_J\ge3}\frac{e_J-1}{v_J-2}
 =\frac{e_F-1}{v_F-2}.
\]
\begin{lemma}\label{lem:intersection-m2}
Suppose $F$ is 2-balanced with $m_2(F)>1$. For any graph $H$ with an edge,
\[
 C(F,H)\ge\frac{e_F}{1+(v_H-2)m_2(F)}.
\]
\end{lemma}

\begin{proof}
Set $\delta=1/m_2(F)$ and use $M=\lfloor Q^{2-\delta}\rfloor$ labels. A point of the graphon is a random subset of the labels, including each independently with probability $Q^{-1}$. Join two points if their subsets intersect. This is a finite step graphon $W_Q$. For any fixed graph $J$ with at least two vertices, the probability that all sampled points share a label is
\[
 1-(1-Q^{-v_J})^M=\Theta(Q^{-(v_J-2+\delta)}).
\]
This is a lower bound on $t(J,W_Q)$.

To bound $t(F,W_Q)$ from above, choose a witnessing label on every edge and partition the edges according to that label. This is the clique cover method for random intersection graphs, as in
\href{https://arxiv.org/abs/1609.01699}{Rybarczyk and Stark}. For a group of $e'$ edges on $v'$ incident vertices, choosing one label and requiring all its incidences costs at most
\[
 M Q^{-v'}\le Q^{-(v'-2+\delta)}\le Q^{-\delta e'}.
\]
The last inequality is the definition of 2-balance if $v'\ge3$, and is equality in the exponent for a single edge. Different groups use distinct labels, so the required incidences are independent even when groups share vertices. Summing over the bounded number of partitions gives
\[
 t(F,W_Q)=O(Q^{-\delta e_F}).
\]
The common-label bound matches this since $\delta e_F=v_F-2+\delta$. Applying the common-label bound to $H$ and taking the ratio of negative logarithms proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stoner-counterexample}]
Every $K_{b,d}$ with $b,d\ge2$ is 2-balanced. Indeed, on $s,t$ incident vertices in its two classes the ratio is at most $(st-1)/(s+t-2)$, which is nondecreasing in both variables wherever defined. Isolated vertices cannot improve the positive maximum. Thus $m_2(K_{b,2})=(2b-1)/b$ and the lemma gives the stated fraction. Its denominator is less than $9b$, and
\[
 10b^2-(b+1)(9b-4)=(b-1)(b-4)>0.
\]
\end{proof}

More generally the same argument disproves the conjecture whenever its hypotheses hold, $b+d>a+c$ and $m_2(K_{a,c})>m_2(K_{b,d})$. The last condition says exactly that the bound in Lemma~\ref{lem:intersection-m2} exceeds $bd/(ac)$. To compare with the other term, observe that $(b+d-2+\delta)/(a+c-2+\delta)$ strictly decreases as $\delta$ increases to one. For $d=2$ the matching inequality follows below.

\section{The exact answer when the smaller new class has size two}

The random intersection lower bound is sharp for the entire $d=2$ case with $c\ge3$. In fact the upper bound needs only one edge besides a complete bipartite graph on two pairs and the edges incident to those pairs.

\begin{theorem}\label{thm:stoner-exact}
Let $a\ge c\ge3$ and $b\ge a+c-2$. Then
\[
 \rho(K_{a,c},K_{b,2})=
 \frac{2b^2}{b+(a+c-2)(2b-1)}.
\]
In particular $\rho(K_{3,3},K_{b,2})=2b^2/(9b-4)$ for every $b\ge4$. Together with $\rho(K_{a,2},K_{b,2})=b/a$ for $b\ge a\ge2$, this determines all cases of Conjecture~5.4 with $d=2$.
\end{theorem}

\begin{proof}
The case $c=2$ follows by monotonicity of the $L^p$ norms of the codegree and the example of a constant graphon. For $c\ge3$, Lemma~\ref{lem:intersection-m2} already gives the lower bound. Fix a graphon $W$ and write
\[
 t=t(K_{b,2},W),\qquad p=t(K_2,W),\qquad s=a+c-2.
\]
Assume $t>0$. For $X=(x_1,x_2)$ define
\[
 U_X(z)=W(x_1,z)W(x_2,z),\qquad
 d_X=\int U_X(z)\,dz,\qquad
 B(X,Y)=U_X(y_1)U_X(y_2).
\]
Thus $B(X,Y)=B(Y,X)$, $\int B(X,Y)\,dY=d_X^2$, $\int d_X^b\,dX=t$, and Jensen gives $p\le t^{1/(2b)}$.

Fix $0<r\le1$. Root $K_{a,c}$ at a pair on each side. Where $\max(d_X,d_Y)>r$, ignoring the edges among the remaining vertices gives a contribution at most
\[
 \int_{\max(d_X,d_Y)>r} B(X,Y)d_X^{c-2}d_Y^{a-2}\,dX\,dY
 \le 2r^{s-b}t.
\]
Indeed the two powers are bounded in product by the larger codegree to power $s-2$, and $s\le b$. On $D=\{X:d_X\le r\}$ keep one additional edge $uv$ across the remaining classes, dropping all the other edges among these vertices. The contribution from $D\times D$ is at most $r^{s-4}T$, where
\[
 L(u,v)=\int_{D\times D} B(X,Y)U_X(v)U_Y(u)\,dX\,dY,
 \qquad T=\int W(u,v)L(u,v)\,du\,dv.
\]

Choose an integer $k\ge2$ with $2k\le b\le4k$, for instance $k=\max(2,\lceil b/4\rceil)$. By H\"older and $W\le1$,
\[
 T^k\le p^{k-1}\int L(u,v)^k\,du\,dv.
\]
Write $P(X_1,\ldots,X_k)=\int\prod_i U_{X_i}(v)\,dv$. The last integral equals
\[
 \int_{(D\times D)^k}\prod_i B(X_i,Y_i)\,
 P(X_1,\ldots,X_k)P(Y_1,\ldots,Y_k)
 \,\prod_i dX_i\,dY_i .
\]
Cauchy--Schwarz and symmetry bound this integral from above by the same expression with the product of the two $P$ factors replaced by $P(X_1,\ldots,X_k)^2$. Expand this square with a fresh pair $Z$, enlarge the $Y_i$ domains to the full space, and integrate the $Y_i$ variables first. The bound becomes
\[
 \int\left(\int_{X\in D} B(X,Z)d_X^2\,dX\right)^k dZ.
\]
Set $\beta=b/k-2\in[0,2]$. As $d_X^2\le r^{2-\beta}d_X^\beta$ on $D$, it suffices to show
\[
 \int\left(\int B(X,Z)d_X^\beta\,dX\right)^k dZ\le t.
\]
Put $\theta=\beta/(b-2)$. H\"older in $X$ bounds the integrand by
\[
 \left(\int B(X,Z)d_X^{b-2}\,dX\right)^{k\theta}
 d_Z^{2k(1-\theta)} .
\]
Since $0\le k\theta\le1$ and $2k(1-\theta)=b(1-k\theta)$, H\"older in $Z$ gives $t^{k\theta}t^{1-k\theta}=t$. Zero powers here mean that the corresponding factor is omitted.

Consequently
\[
 t(K_{a,c},W)\le 2r^{s-b}t+
 r^{s-b/k} t^{1/k+(1-1/k)/(2b)}.
\]
Taking $r=t^{(2b-1)/(2b^2)}$ gives
\[
 t(K_{a,c},W)\le 3t^{[b+s(2b-1)]/(2b^2)} .
\]
Apply this to tensor powers of $W$ and take roots to remove the factor three. If $t=0$ then $p=0$, so the inequality holds in all cases.
\end{proof}

\begin{corollary}\label{lem:next-interpolate}
Take $a,c,b$ as in Theorem~\ref{thm:stoner-exact} and put $s=a+c-2$, let $J$ be a spanning subgraph of $K_{a,c}$ containing all edges incident with two fixed vertices on each side and at least one further edge. Then
\[
 t(J,W)\le t(K_2,W)^{1-s/b}\,t(K_{b,2},W)^{s/b}.
\]
Consequently $\rho(J,K_{b,2})$ has the same value as $\rho(K_{a,c},K_{b,2})$.
\end{corollary}
\begin{proof}
The preceding upper bound used only the indicated edges. Before bounding $p$ by Jensen, it gives $t(J,W)\le 2r^{s-b}t+r^{s-b/k}p^{1-1/k}t^{1/k}$. For $p>0$ take $r=(t/p)^{1/b}\le1$ and use tensor powers to remove the factor three. For $p=0$ both sides vanish. The bound on the exponent follows by Jensen as before and the lower bound uses Lemma~\ref{lem:intersection-m2}, which needs only the vertex count of $J$.
\end{proof}
\subsection{Infinitely many optimizers with one graph fixed}

\href{https://arxiv.org/pdf/2506.12151\#page=6}{Blekherman, Raymond, Razborov and Wei, Theorem 2.6}, show that finitely many optimizing sequences do not suffice for pairs of even cycles. Here one can keep one graph fixed.

\begin{corollary}
Fix $a\ge c\ge3$ and put $s=a+c-2$. For all $b>s$, no single graphon with $0<t(K_{a,c},W)<1$ realizes $C(K_{b,2},K_{a,c})$. Furthermore a given sequence of graphons can realize the exponent, in the sense of convergence of the log ratio, for at most one such $b$.
\end{corollary}

\begin{proof}
Let $h=t(K_{a,c},W)$ and use $p,t$ as above. For $0<h<1$ all three densities are strictly between zero and one. The preceding corollary and Jensen give
\[
 \frac{\log h}{\log t}\ \ge\ \frac{s}{b}
   +\left(1-\frac{s}{b}\right)\frac{\log p}{\log t}
 \ \ge\ \frac{s}{b}+\frac{1-s/b}{2b}.
\]
The final value equals the reciprocal of the sharp exponent. Along any realizing sequence we therefore have
\[
 \frac{\log p}{\log t}\longrightarrow\frac1{2b},
 \qquad \frac{\log h}{\log p}\longrightarrow 1+2s-\frac{s}{b}.
\]
The latter limit identifies $b$ with $K_{a,c}$ fixed.

For exact equality in one graphon, $t=p^{2b}$ forces the codegree $d_X$ to be constant $p^2$ almost everywhere by equality in Jensen. Thus $W$ is constant almost everywhere. For example, the square of the self-adjoint integral operator with kernel $W$ annihilates mean-zero functions, so the operator itself does too. But then $\log h/\log p=ac$, which is strictly greater than $1+2s-s/b$ since $(a-2)(c-2)\ge1$.
\end{proof}

\subsection{A necessary condition for graph domination}

Write $F\succeq H$ if $t(F,W)^{1/e_F}\ge t(H,W)^{1/e_H}$ for every graphon $W$, as in
\href{https://arxiv.org/abs/2305.16542}{Behague, Crudele, Noel and Simbaqueba}. The label construction gives a general obstruction to this relation.

\begin{corollary}\label{cor:domination-m2}
If $F$ and $H$ have at least two edges each and $F\succeq H$, then $m_2(F)\ge m_2(H)$. Here $m_2$ denotes the maximum over subgraphs as above, with no balance assumption.
\end{corollary}

\begin{proof}
Put $\delta=1/m_2(F)$. Since any two edges have at most four endpoints, $0<\delta\le2$. Give the graphon $(e_H+1)\lfloor Q^{2-\delta}\rfloor$ labels instead of $M$. This only changes constants in the edge partition estimate, which gives $t(F,W_Q)=O(Q^{-\delta e_F})$ by the definition of $m_2(F)$.

For every $J\subseteq H$ with $v_J\ge3$, use one pool of $\lfloor Q^{2-\delta}\rfloor$ labels to ask that all vertices of $J$ share a label. For each edge of $H$ outside $J$, use its own fresh pool of the same size and ask that its endpoints share a label there. Independence gives
\[
 t(H,W_Q)\ge \Omega\!\left(Q^{-(v_J-2+\delta)-\delta(e_H-e_J)}\right).
\]
Domination would give $t(H,W_Q)=O(Q^{-\delta e_H})$, so $v_J-2\ge\delta(e_J-1)$. Taking the maximum proves the result.
\end{proof}

\section{Joint density profiles of complete bipartite graphs}
\label{sec:next-bicliques}

Write $t_{i,j}=t(K_{i,j},W)$ for a graphon $W$, and $p=t_{1,1}$. We use the order
$\rho(G,H)=\sup_W \log t(H,W)/\log t(G,W)$ of
\href{https://arxiv.org/pdf/2211.09870\#page=2}{Stoner, Definition~1.3}.
In the supremum use $0<t(G,W)<1$ and $t(H,W)>0$. Here we determine all monomial inequalities simultaneously for any number of stars and $K_{i,2}$ coordinates, one $K_{a,c}$ coordinate, and the edge. The proof combines the two-class interpolation argument from the preceding work with entropy and explicit constructions. We also give a bound for the part of
\href{https://arxiv.org/pdf/2211.09870\#page=14}{Stoner's Conjecture~5.4}
where the smaller class of the second biclique has more than two vertices.

\subsection{Interpolation and links}

Taking $J=K_{a,c}$ in Corollary~\ref{lem:next-interpolate} gives $t_{a,c}\le p^{1-s/b}t_{b,2}^{s/b}$ whenever $a\ge c\ge3$, $s=a+c-2$ and $b\ge s$. We first pass this inequality to a common neighbourhood. This explains why a result about side two constrains pairs in which both sides are large.

\begin{theorem}\label{thm:next-link}
For $a\ge c>d\ge2$ and $b+d\ge a+c$, put
$\theta=(a+c-2d+2)/(b-d+2)$. Then
\[
 t_{a,c}\le t_{d-1,d-1}^{1-\theta}t_{b,d}^{\theta},
 \qquad
 \rho(K_{a,c},K_{b,d})\le
 \frac{bd}{(1-\theta)(d-1)^2+\theta bd}.
\]
The interpolation weight $\theta$ cannot be increased.
\end{theorem}
\begin{proof}
It suffices to work in finite simple hosts by graphon approximation.
Fix an ordered homomorphic image of $K_{h,h}$ with $h=d-2$ and classes $X,Y$. Take two copies of the entire host vertex set and retain only crossing edges $uv$ with $u$ adjacent to all of $Y$ and $v$ adjacent to all of $X$. Let $q_{i,j}$ be the density in this bipartite host for the specified orientation of the classes, using the whole host order in each coordinate. Its ordinary graph density is $2^{-i-j}(q_{i,j}+q_{j,i})$.
Apply Corollary~\ref{lem:next-interpolate} to the new host for $a-h,c-h,b-h$. Since $a+c-2h=2(1-\theta)+(b-h+2)\theta$, this gives
\[
 \frac{q_{a-h,c-h}+q_{c-h,a-h}}{2}
 \le q_{1,1}^{1-\theta}
 \left(\frac{q_{b-h,2}+q_{2,b-h}}2\right)^\theta.
\]
Integrate over all root tuples with the $K_{h,h}$ indicator as weight and use H\"older. Interchanging the two root classes shows that each orientation gives the same integral. This proves the first bound, including $h=0$ with empty roots.
The second follows from $t_{d-1,d-1}\le t_{b,d}^{(d-1)^2/(bd)}$, by applying monotonicity of power means once on each side.
A union of two equal disjoint cliques gives equality in the first bound, with $0<t_{b,d}<t_{d-1,d-1}<1$.
\end{proof}

For example, the theorem gives $\rho(K_{4,4},K_{6,3})\le45/38$. The random intersection lower bound is $126/109$. Indeed use labels with incidence probability $Q^{-1}$ and $Q^{2-7/17+o(1)}$ independent labels, joining points with a common label. The calculation below gives the claimed bound. These estimates leave a gap. The upper bound in Theorem~\ref{thm:next-link} strictly improves the combination of equal-order majorization and power means, which gives $b/(a+c-d)$, whenever $b+d>a+c$.

\section{A polyhedral description}

\why{How to read the inequalities.}
The coordinates are negative logarithms. A construction that makes all coordinates at least their desired values and is tight in one coordinate supplies a witness for that coordinate. To use several witnesses together, put them in disjoint blocks of fixed positive measures and put zero between blocks. A connected test graph must map into one block. Its density is a sum whose leading term comes from a block with the \emph{smallest} cost. Thus separate witnesses suffice. This observation explains the repeated one-coordinate constructions below.

Fix $a\ge c\ge3$ and finite index sets $I,J\subseteq\{2,3,\ldots\}$. Take the closure of the vectors
\[
 x=-\log_Q p,\qquad y=-\log_Q t_{a,c},\qquad
 z_i=-\log_Q t_{i,2}\ (i\in I),\qquad
 \ell_j=-\log_Q t_{j,1}\ (j\in J)
\]
over graphons with $p>0$ and bases $Q>1$. This is the density tropicalization in negative logarithms. Finite simple hosts give the same closure.

\begin{theorem}\label{thm:next-biclique-profile}
The joint density tropicalization is the rational polyhedral cone specified by the following conditions.
\begin{enumerate}
\item All coordinates are nonnegative, $y\le acx$, $z_i\le 2ix$ and $\ell_j\le jx$.
\item For each $j\in J$ there are $U,V\ge0$ with
\[
 U+V\ge x,\quad c(U+aV)\ge y,\quad 2(U+iV)\ge z_i,\quad
 U+kV\ge\ell_k,\quad U+jV=\ell_j
\]
for every $i\in I$ and $k\in J$.
\item For each $i\in I$ there exist $u\ge v\ge0$, $w\ge0$ and $0\le m\le u$, which may depend on $i$. Set $H=u+v+w-m$ and $R_k=u-m+k(v+w)$. Require
\begin{align*}
 H&\ge x, &R_j&\ge\ell_j \quad(j\in J),\\
 cu+av+acw-m&\ge y, & cR_a&\ge y,\\
 2u+k(v+2w)-m&\ge z_k, &2R_k&\ge z_k \quad(k\in I),\\
 2u+i(v+2w)-m&=z_i. &&
\end{align*}
\item There is a number $r\ge0$ such that, with $s=a+c-2$,
\begin{align*}
 y-(a-c)r&\ge cx, & y-sr&\ge x,\\
 z_i&\le \tfrac{2}c(y-ar)+ir, &
 z_i&\le y+(i-s)r \qquad(i\in I),\\
 \ell_j&\le \tfrac1c(y-ar)+jr, &
 \ell_j&\le y+(j-1-s)r \qquad(j\in J).
\end{align*}
\end{enumerate}
In particular the description has quadratic size in $|I|+|J|+1$.
\end{theorem}

\begin{proof}[Necessity]
Work in an $n$-vertex host with at least one edge. The first conditions follow from power means on each class. We use base-$Q$ entropies throughout. For a tuple $P$ of $k$ vertices write $f(P)=k\log_Q n-\mathrm H(P)$ and $f(P\mid R)=k\log_Q n-\mathrm H(P\mid R)$. These costs are nonnegative and conditioning can only increase them. A random homomorphism of a graph has cost at least the negative log of its density, with equality for the uniform homomorphism.
For convenience define the costs $z_i$ and $\ell_j$ for all positive indices even if a coordinate was omitted. In particular $z_1=\ell_2$. We will use
\[
 z_i\le 2\ell_i,\qquad y\le c\ell_a,\qquad
 \ell_{i+1}\le z_i .
\]
The first two follow by power means. For the third take an edge of $K_{i,2}$ and drop all edges not incident to its endpoints. The resulting double star has density $\int W(u,v)d(u)d(v)^{i-1}\,du\,dv$ with $d$ the degree function. H\"older with measure $W(u,v)\,du\,dv$ bounds this by $t_{i+1,1}$.

\paragraph{Supporting a prescribed $\ell_j$.}
Take a uniform star homomorphism, let $U$ be the cost of its centre and $V$ the conditional cost of a leaf given the centre. Given the centre the leaves are independent, so $\ell_j=U+jV$. Sampling any number of leaves gives $\ell_k\le U+kV$. The other inequalities in item 2 follow immediately.

\paragraph{Supporting a prescribed $z_i$.}
Take a uniform $K_{i,2}$ homomorphism with classes $X_1,\ldots,X_i$ and $Y_1,Y_2$. Set
\[
 A=f(Y_1,Y_2),\quad B=f(X_1\mid Y_1,Y_2),\quad
 C=f(X_1),\quad D=f(Y_1),\quad F=f(X_1,Y_1).
\]
Given the $Y$ pair, the $X$ variables are independent and uniform on the common neighbourhood. We may sample as many as needed. Thus $z_i=A+iB$, $z_k\le A+kB$ and $C\le B$.
We claim $2C\le A$. When $i=2$ this follows from symmetry and subadditivity of entropy. Otherwise put $A'=f(X_1,X_2)$. The cost of the four variables $X_1,X_2,Y_1,Y_2$ equals $A+2B$. Conditional subadditivity and symmetry give
\[
 f(Y_1\mid X_1,X_2)\le \tfrac12(A+2B-A').
\]
Sampling $i$ independent copies of $Y_1$ conditional on the $X$ pair yields
\[
 A+iB=z_i\le A'+\tfrac i2(A+2B-A'),
\]
so $2C\le A'\le A$.

Let $E=\max(C,D)$, so $2E\le A$. Choose
\[
 m=A-2E,\qquad u=A-E,\qquad
 v=\max\{C,2(F-E)-B\},\qquad w=(B-v)/2.
\]
We have $F-E\le F-D\le B$ by conditioning, so $v\le B$. Also $A+B=f(X_1,Y_1,Y_2)\ge2F-C$ and hence $v\le A-E=u$. We get $H=E+(B+v)/2\ge F\ge x$. By taking the endpoint of cost $E$ as centre and sampling the other endpoint independently conditional on it,
\[
 \ell_k\le E+k(F-E)\le R_k.
\]
These bounds and $2u-m=A$ prove all of item 3 except $cu+av+acw-m\ge y$.

Let $P=(X_1,\ldots,X_a)$ be sampled as above. Given $P$, draw $c$ independent copies from the conditional law of $Y_1$. Since $f(P,Y_1,Y_2)=A+aB$, this gives
\[
 y\le \tfrac c2(A+aB)-\tfrac{c-2}2 f(P).
\]
We have $f(P)\ge aC$. We also have
\[
 A+aB+f(P)\ge 2f(P,Y_1)\ge 2D+2a(F-D)\ge 2E+2a(F-E).
\]
Consequently $f(P)\ge av-m$ for either choice in the maximum defining $v$. Substitution gives exactly the remaining inequality.

\paragraph{Supporting $y$.}
Now take a uniform $K_{a,c}$ homomorphism with classes $X_1,\ldots,X_a$ and $Y=(Y_1,\ldots,Y_c)$. Write
\[
 B=f(X_1\mid Y),\qquad v=f(Y)/c=(y-aB)/c.
\]
As $f(Y_1)\le v$, we have $B+v\ge f(X_1,Y_1)\ge x$.
The cost of the first two $Y$ variables is at most $2v$ by exchangeability and the chain rule. Sampling further $X$ variables conditionally on the first two $Y$ variables or just the first one gives
\[
 z_i\le 2v+iB,\qquad \ell_j\le v+jB .
\]
If $B\le y/(a+c)$ then $v\ge B$, and $r=B$ satisfies item 4. Indeed $y-(a-c)B=c(v+B)$ and $y-sB=2B+c(v-B)\ge v+B$. In each of the last two rows of item 4 the right-hand affine bound is at least the other one.

Suppose instead $B>y/(a+c)=r_0$. The sequence $z_i$ is concave, since $t_{i,2}$ is the $i$th moment of the codegree. We have $z_s\le y$ by Corollary~\ref{lem:next-interpolate}. For $i>s$ the same lemma gives
\[
 (z_i-y)/(i-s)\le (y-x)/s .
\]
For $i<s$ we claim $z_i\le(i+2)r_0$. If $i\le2a/c$, this follows from $z_i\le2(y-aB)/c+iB$ and $B>r_0$.
For $2a/c\le i<s$, it is precisely
\href{https://arxiv.org/pdf/2211.09870\#page=13}{Stoner's Theorem~5.3}, which gives
$\rho(K_{a,c},K_{i,2})=(i+2)/(a+c)$ in this range.

By concavity and $z_s\le y$, each right-hand slope $(z_k-y)/(k-s)$ for $k>s$ is at most every left-hand slope $(y-z_i)/(s-i)$ for $i<s$.
Also $y=aB+cv\ge (a-c)B+cx$ gives $2r_0\ge x$. Hence there is an $r$ with
\[
 r_0\le r\le (y-x)/s,\qquad z_i\le y+(i-s)r\quad(i\in I\cup\{j-1:j\in J\}).
\]
For instance take the largest of $r_0$ and the finitely many right-hand slopes in this index set. Since $\ell_j\le z_{j-1}$, this also bounds the star coordinates.
Now $(y-ar)/c\le r$, so in the last two rows of item 4 the first affine bound is at least the second. Moreover $y-(a-c)r\ge cx$ follows by substituting $r\le(y-x)/s$ and $2y\ge(a+c)x$. This proves necessity. The projection of the resulting rational polyhedral cone is closed, so these conditions hold in the closure.
\end{proof}

\begin{proof}[Sufficiency]
It suffices to realize rational feasible data, since rational points are dense in a rational polyhedral cone.
Work at scale $Q\to\infty$. Say a graph has cost $e$ in a construction when its density is $Q^{-e+o(1)}$. Each construction below realizes one desired coordinate and has costs at least the prescribed values on all the other coordinates. Combining the constructions in disjoint parts of fixed positive measures takes the minimum of the costs for each connected graph, proving the claim.

Use the constant graphon $Q^{-x}$ to support the edge. For item 2 take two disjoint parts of measures $Q^{-U}/2$ and $1/2$, put value $Q^{-V}$ between them, and put zero elsewhere. The costs of the edge, $K_{a,c}$, $K_{i,2}$ and $K_{k,1}$ are $U+V$, $c(U+aV)$, $2(U+iV)$ and $U+kV$ respectively. This realizes $\ell_j$.

\paragraph{Asymmetric random labels.}
For item 3 take two parts of measure $1/2$. Give each point a random subset of $M=\lfloor Q^m\rfloor$ labels, including each independently with probability $Q^{-u}$ on the first side and $Q^{-v}$ on the second. Put weight $Q^{-w}$ between points on opposite sides sharing a label, and zero elsewhere. This is a finite step graphon.

For $A\ge C\ge1$ the cost of $K_{A,C}$ is at least
\begin{equation}\label{eq:next-label}
 \min\{AC H,\ C R_A,\ Cu+Av+ACw-m\}.
\end{equation}
To see this, partition the edges by a choice of witnessing label for each edge. This is the clique cover argument for random intersection graphs, as in
\href{https://arxiv.org/abs/1609.01699}{Rybarczyk and Stark}.
For a group with $i,k$ incident vertices in the two classes, let $\alpha,\beta$ be the two incidence exponents in the chosen orientation, so $\{\alpha,\beta\}=\{u,v\}$. Summing over labels costs at least $i\alpha+k\beta-m$ before the edge weights. Different groups use distinct labels, so the probabilities of the required incidences multiply. There are only finitely many partitions.
Since $m\le u$, the group's cost is nonnegative. It has at most $ik$ edges, so its cost per edge is at least
\[
 w+\alpha/k+\beta/i-m/(ik).
\]
This expression is bilinear in $1/i,1/k$ and hence minimized at a corner of $[1/A,1]\times[1/C,1]$. Over the two orientations, $(i,k)=(1,1)$ gives $H$, and $(A,C)$ gives $w+(Cu+Av-m)/(AC)$. For the other corners, the smaller star cost per edge at length $q$ is $w+v+(u-m)/q$, minimized at $q=A$. This proves~\eqref{eq:next-label}.

By items 1 and 3 all these costs meet the required lower bounds. For $K_{i,2}$ with the smaller class in the first part, the probability that all points share some label is
\[
 1-(1-Q^{-2u-iv})^M=\Theta(Q^{m-2u-iv}).
\]
With the edge weights this gives cost at most $2u+i(v+2w)-m=z_i$, as required.

\paragraph{Supporting the remaining biclique.}
For item 4, first suppose $r\le y/(a+c)$. Take two parts of measures $Q^{-(y-ar)/c}/2$ and $Q^{-r}/2$ and join them completely. The first part is the smaller. By item 4 all costs meet the required lower bounds, with equality for $K_{a,c}$.

Finally let $r\ge y/(a+c)$ and put $h=y-sr$. We have $x\le h\le 2r$. Take $M=\lfloor Q^{2r-h}\rfloor$ labels, with incidence probability $Q^{-r}$ on both sides and edge weight one.
The same corner calculation applies with $u=v=r$, $w=0$ and $m=2r-h$. Even if $m>r$, the group cost remains nonnegative since $m\le2r$. For $A\ge C\ge1$ the minimum of the four corner costs, multiplied by $AC$, is now
\[
 \min\{AC h,\ h+(A+C-2)r\}.
\]
Indeed if $h\le r$, each star costs at least $h$ per edge. If $h\ge r$, the length-$A$ star gives $C(h+(A-1)r)$, which exceeds or equals the full-group cost by $(C-1)(h+(A-2)r)$.
Items 1 and 4 ensure that both bounds suffice for every required coordinate. Asking all the vertices of $K_{a,c}$ to share a label gives cost at most $h+sr=y$, proving equality. This finishes the construction.
\end{proof}

\subsection{An explicit three-coordinate case}

\begin{corollary}\label{cor:next-biclique-three}
Fix $a\ge c\ge3$ and $b\ge s=a+c-2$. In the slice $x=1$ the possible values of $y$ and $z=z_b$ are exactly
\[
 2\le z\le 2b,\qquad
 \max\left\{c+\frac{(a-c)(z-2)}{b-2},\ 1+\frac{s(z-1)}b\right\}
 \le y\le\min\{ac,cz/2\}.
\]
\end{corollary}
\begin{proof}
The bounds on $z$ follow from a matching and power means. The upper bounds on $y$ follow from $t_{a,c}\ge p^{ac}$ and $t_{a,c}\ge t_{a,2}^{c/2}\ge t_{b,2}^{c/2}$. The second lower bound on $y$ is Corollary~\ref{lem:next-interpolate}. For the first, take $c-2$ independent edges disjoint from $K_{a-c+2,2}$ inside $K_{a,c}$. With $\lambda=(a-c)/(b-2)$ this gives
\[
 t_{a,c}\le p^{c-2}t_{a-c+2,2}
 \le p^{c-2}t_{2,2}^{1-\lambda}t_{b,2}^\lambda
 \le p^{c-2\lambda}t_{b,2}^\lambda .
\]
It suffices to realize the vertices because the tropicalization is convex by tensor products. In $(z,y)$ order the lower boundary has endpoints $(2,c)$ and $(2b,1+s(2b-1)/b)$ and a bend at $((b+2)/2,(a+c)/2)$. These points come respectively from a complete bipartite graphon with one part of order $Q^{-1}$ and the other of constant measure, the label construction with $h=1$ and $r=(2b-1)/b$, and a clique of measure $Q^{-1/2}$. The label construction has the claimed $K_{a,c}$ cost since $ac\ge2(a+c-2)$ for $a,c\ge3$.
The upper boundary reaches $(2a,ac)$ by combining a component of constant edge weight $Q^{-1}$ with a complete bipartite component having one part of order $Q^{-a}$ and the other of constant measure. Its final point $(2b,ac)$ comes from the constant graphon alone.
\end{proof}

\section{A fixed smaller side of any size}

The asymmetric construction also works with any fixed smaller side. It allows an additional biclique whose smaller side and total order both increase.

\begin{theorem}\label{thm:next-fixedside}
Fix $q\ge2$. For any finite family consisting of stars and bicliques $K_{i,q}$ with $i\ge q$, the density tropicalization is rational polyhedral. One may also include one $K_{a,c}$ with $a\ge c>q$ provided $a+c\ge i+q$ for every selected $i$. In both cases a quadratic-size extended formulation suffices.
\end{theorem}

\begin{proof}
It suffices to give the formulation with the additional graph, since one can take $a$ sufficiently large and project away that coordinate. One may also add and then remove the edge. Use Theorem~\ref{thm:next-biclique-profile} with the following changes, now writing $z_i=-\log_Q t_{i,q}$.
\begin{itemize}
\item In item 1 replace $2ix$ by $qix$. In item 2 replace $2(U+iV)$ by $q(U+iV)$.
\item In item 3 replace $2u+k(v+2w)-m$ by $qu+k(v+qw)-m$, including in the equality for $i$, and replace $2R_k$ by $qR_k$.
\item In item 4 replace the two inequalities for $z_i$ by
\[
 z_i\le \tfrac qc(y-ar)+ir,\qquad
 z_i\le y+(i+q-2-s)r.
\]
\end{itemize}
Sufficiency uses exactly the four constructions above. In particular the full label group now costs $qu+i(v+qw)-m$ in item 3 and $h+(i+q-2)r$ in the symmetric label construction for item 4.

For necessity, power means give $z_i\le q\ell_i$ and the star argument is unchanged. To support $z_i$, use a uniform $K_{i,q}$ homomorphism with classes $X_1,\ldots,X_i$ and $Y=(Y_1,\ldots,Y_q)$. Set
\[
 A=f(Y),\quad B=f(X_1\mid Y),\quad
 C=f(X_1),\quad D=f(Y_1),\quad F=f(X_1,Y_1),\quad E=\max(C,D).
\]
Then $z_i=A+iB$ and $z_k\le A+kB$. We have $qE\le A$. Indeed $qD\le A$ and $A'=f(X_1,\ldots,X_q)\ge qC$. If $i=q$ symmetry gives $A'=A$. If $i>q$, condition on these $q$ variables and independently resample $i$ copies of $Y_1$. This gives
\[
 A+iB\le A'+\tfrac iq(A+qB-A'),
\]
so $A'\le A$ again. Take
\[
 u=\frac{A-E}{q-1},\qquad m=\frac{A-qE}{q-1},\qquad
 v=\max\left\{0,\frac{q(F-E)-B}{q-1}\right\},\qquad
 w=\frac{B-v}{q}.
\]
Since $F-E\le B$ and $A+B\ge qF-(q-1)C$, these satisfy $v\le B$ and $v\le u$. Also $qu-m=A$, $v+qw=B$ and $u-m=E$. Thus $R_j\ge E+j(F-E)\ge\ell_j$, and this includes $R_1\ge x$.
As before, sample $P=(X_1,\ldots,X_a)$ conditionally on $Y$. Since
\[
 A+aB+(q-1)f(P)\ge qf(P,Y_1)\ge qE+qa(F-E),
\]
we have $f(P)\ge av-m$. Resampling $c$ copies of $Y_1$ conditionally on $P$ gives
\[
 y\le \tfrac cq(A+aB)-\tfrac{c-q}{q} f(P)
 \le cu+av+acw-m.
\]
This proves the modified item 3.

To support $y$, use $B,v,r_0$ from the proof of item 4 above. Projection to $q$ of the $Y$ variables gives $z_i\le qv+iB$, and $r=B$ works if $B\le r_0$. Otherwise, for $i+q\le a+c$ we have
\[
 z_i\le(i+q)r_0 .
\]
For $i\le qa/c$ use $z_i\le q(y-aB)/c+iB$, and for $i\ge qa/c$ use Stoner's Theorem~5.3.
Put $n=a+c-q$. In particular $z_n\le y$. For the stars we may choose $r\in[r_0,(y-x)/s]$ large enough that
\[
 \ell_j\le y+(j-1-s)r \quad (j\in J)
\]
by the previous proof with no selected $K_{i,2}$ coordinates. Choose the smallest such $r$, namely the maximum of $r_0$ and the slopes $(\ell_j-y)/(j-1-s)$ with $j>s+1$ in $J$.
For each of these indices $j$, take $k=j+1-q>n$. A spanning double star in $K_{k,q}$ and H\"older give $\ell_j\le z_k$. The sequence $z_i$ extended to all $i\ge q$ is concave, as before. For $i<n$ this implies
\[
 \frac{\ell_j-y}{j-1-s}\le
 \frac{z_k-y}{k-n}\le\frac{y-z_i}{n-i}.
\]
The initial value $r_0$ satisfies the same upper bound by $z_i\le(i+q)r_0$. Thus $z_i\le y+(i-n)r$ for all selected $i$, including $i=n$. Since $r\ge r_0$, this implies the other required bound on $z_i$, completing item 4.
\end{proof}

\section{Fixed total order and fixed larger class}

There is a second family with especially simple witnesses. It includes all bicliques of a fixed order, and also all bicliques whose larger class has a fixed size. Additional stars can be included up to the smallest larger class size.

\begin{theorem}\label{thm:next-affine}
Fix $0\le\lambda\le1$ and $L>0$. Select finitely many pairs of integers $a_c\ge c\ge 1$ satisfying $a_c+\lambda c=L$. Write $y_c=-\log_Q t_{a_c,c}$ and include any finite set of star coordinates $\ell_j=-\log_Q t_{j,1}$ with $1\le j\le\min_c a_c$. The density tropicalization consists exactly of the nonnegative vectors satisfying these conditions.
\begin{enumerate}
\item For each selected star index $j$, there exist $U,V\ge0$ with
\[
 \ell_j=U+jV,\qquad \ell_k\le U+kV,\qquad y_c\le c(U+a_cV)
\]
for all selected $k,c$.
\item For each selected biclique index $c$, there exist $u\ge v\ge0$ with
\[
 y_c=cu+a_cv,\qquad y_k\le ku+a_kv,\qquad \ell_j\le u+jv
\]
for all selected $k,j$.
\end{enumerate}
\end{theorem}

\begin{proof}
The star condition follows from conditional sampling at the centre as above. Its witness has one part of cost $U$, a second part of constant measure and crossing weight $Q^{-V}$. The biclique condition has an even simpler witness, a complete bipartite graphon with part measures $Q^{-u}/2$ and $Q^{-v}/2$. Disjoint unions prove sufficiency.

We show necessity of the second condition. The costs $y_c$ are concave in the selected indices $c$. Indeed let $i<c<k$ be three such indices and write $c=\theta i+(1-\theta)k$, whence $a_c=\theta a_i+(1-\theta)a_k$. Root $K_{a_c,c}$ at $K_{a_k,i}$ and drop the edges between the remaining classes. Conditional on the roots, the remaining factors are powers of the two common-neighbourhood densities with exponents $\theta(a_i-a_k)$ and $(1-\theta)(k-i)$. H\"older with the root edge product as weight gives $t_{a_c,c}\le t_{a_i,i}^{\theta}t_{a_k,k}^{1-\theta}$.

Fix $c$ and abbreviate $a=a_c$, $y=y_c$. For a uniform $K_{a,c}$ homomorphism in a finite host let $X,Y$ denote the two tuples, in this order. Define
\[
 A=f(Y),\quad A'=f(X),\quad B=f(X_1\mid Y),\quad D=f(Y_1\mid X).
\]
Then $y=A+aB=A'+cD$. Consider the two pairs
\[
 (u_0,v_0)=(A/c,B),\qquad (u_1,v_1)=(D,A'/a).
\]
Both satisfy $cu+av=y$, as well as all star inequalities $\ell_j\le u+jv$. For the first pair, sample the star leaves conditionally on one $Y$ variable, using $f(Y_1)\le A/c$ and $f(X_1\mid Y_1)\le B$. For the second pair use $j\le a$. Conditional exchangeability and the chain rule give
\[
 \ell_j\le f(Y_1)+\tfrac ja f(X\mid Y_1)
 = (1-j/a) f(Y_1)+(j/a)(A'+D)
 \le D+jA'/a.
\]

Write $s_i=u_i-\lambda v_i$ for $i=0,1$. We have $s_0\le s_1$ since $A/c\le D$ and $A'/a\le B$. For every selected $k<c$, the first $k$ coordinates of $Y$ have cost at most $kA/c$, and we may sample $a_k$ neighbours conditionally on them with cost at most $B$ each. Thus $y_k\le ku_0+a_kv_0=y+(k-c)s_0$. For $k>c$ use $a_k\le a$ and the same reasoning starting with $X$, to obtain $y_k\le y+(k-c)s_1$.

To ensure $u\ge v$ we need a slope at least $s_*=(1-\lambda)y/(a+c)$. First, $s_1\ge s_*$. Indeed $f(X_1,\ldots,X_c)\le A$ by the resampling argument proving $A'\le A$ in the preceding theorem, applied to the first $c$ coordinates. For $c=1$ this also follows by sampling $a$ copies of $Y_1$ conditionally on $X_1$ when $a>1$, with the same computation. Thus
\[
 A'\le\min\{aB,\ A+(a-c)B\}\le ay/(a+c).
\]
For the last inequality use the first term when $cB\le A$ and the second otherwise. This gives $v_1\le y/(a+c)\le u_1$ as required.
Second, for $k<c$ we have $a_k\ge a$ and $a_k+k\le a+c$. By
\href{https://arxiv.org/pdf/2211.09870\#page=13}{Stoner's Theorem~5.3},
$y_k\le (a_k+k)y/(a+c)=y+(k-c)s_*$.

It follows that the maximum of $s_0,s_*$ and all right slopes $(y_k-y)/(k-c)$ for $k>c$ lies in $[s_0,s_1]$ and is at most every left slope by concavity and the two bounds for $k<c$. Take the corresponding convex combination of the two pairs. Its slope gives all required inequalities and $u\ge v$, proving necessity.
\end{proof}

\clearpage
\phantomsection

\end{document}